\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\partial}
\newcommand{\dhh}{\partial^{(2)}}
\begin{document}
\title[Wilson primes for plane curves with one point at infinity]{Wilson primes for coordinate rings\\ of plane curves with one point at infinity}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{25 November 2026}
\begin{abstract}
Let $A=\F_q[x,y]/(F)$ be the coordinate ring of a smooth affine plane curve
$F=y^a-\alpha x^b+\sum_{ai+bj<ab}c_{ij}x^iy^j$ with $\gcd(a,b)=1$; such a curve has one point at infinity. With the
Wilson product $W_d$ attached to the monomial basis, we prove for every prime element $\pi$ of degree $d$ the
congruence $W_d\equiv-1+\pi\,(E(\pi)+K_\pi D\pi)/(D\pi)^2\pmod{\pi^2}$, where $D$ is the invariant derivation, $E$ an
explicit second order operator and $K_\pi$ a correction term defined by a canonical decomposition involving at
most $g$ monomials. This extends to all
these curves the theorem proved for hyperelliptic curves in \cite{G3}. For the curves $y^a=f(x)$ and the prime
elements $P(y)$ the correction vanishes; when $f'$ is a non-zero constant and the second Hasse derivative of $f$ is
zero, $P(y)$ is a Wilson prime if and only if the second Hasse derivative of $P$ is zero, which is Thakur's criterion
for $\F_q[t]$ with $y$ in the role of $t$. We deduce infinitely many Wilson primes on $y^a=x^p-x+\alpha$ over
$\F_p$ for every odd $p$ and every $a\ge2$ prime to $p$, and on $y^a=x^4+x+1$ over $\F_2$ for every odd $a\ge3$.
\end{abstract}
\maketitle

\section{Setting and statements}
Let $k=\F_q$ of characteristic $p$, and let $a,b\ge2$ be coprime integers. Let
\[ F(x,y)=y^a-\alpha x^b+\sum_{ai+bj<ab}c_{ij}\,x^iy^j\in k[x,y],\qquad\alpha\in k^\times, \]
and assume that the affine curve $C\colon F=0$ is smooth over $\bar k$. Put $A=k[x,y]/(F)$. In coding theory these
are the $C_{ab}$ curves of Miura \cite{Mi}; the case $a=2$ is the imaginary hyperelliptic model of \cite{G3}.
\begin{lemma}\label{lem:cab}
$F$ is absolutely irreducible. The smooth projective model of $C$ has exactly one point $\infty$ outside $C$; it is
$k$-rational, and $\deg:=-\ord_\infty$ satisfies $\deg x=a$, $\deg y=b$. The ring $A$ is the ring of functions
regular outside $\infty$, a Dedekind domain with $A^\times=k^\times$. The monomials $x^iy^j$, $i\ge0$, $0\le j<a$,
form a $k$-basis of $A$, their degrees $ai+bj$ are pairwise distinct and fill the semigroup $S=a\mathbb N+b\mathbb N$,
whose complement in $\mathbb N$ has $g=(a-1)(b-1)/2$ elements, the genus of $C$. Moreover $F_y:=\partial F/\partial y$
is not zero in $A$.
\end{lemma}
For $s\in S$ let $m_s$ be the monomial $x^iy^j$ ($0\le j<a$) of degree $s$; note $x\,m_s=m_{s+a}$. We write
$u=\sum_su_sm_s$ for $u\in A$. A \emph{prime element} is a $\pi\in A$ such that $A/\pi$ is a field; its degree is
$d=\dim_kA/\pi=\deg\pi\in S$. We do not assume that $A$ is principal.
\begin{definition}\label{def}
For $d\in S$, $d\ge2$, $V_d$ is the $k$-span of the $m_s$ with $s\in S$, $s-d\notin S$, and
$W_d=\prod_{v\in V_d\setminus\{0\}}v$. A prime element $\pi$ of degree $d$ is a \emph{Wilson prime} if
$W_d\equiv-1\pmod{\pi^2}$.
\end{definition}
\begin{lemma}\label{lem:res}
If $u\in A$ has degree $d\ge1$ (so $d\in S$), then $A=V_d\oplus uA$. In particular, for a prime element $\pi$ of degree $d$ the map
$V_d\to A/\pi$ is bijective and $W_d\equiv-1\pmod\pi$.
\end{lemma}
\begin{proof}
The degree of a non-zero element of $V_d$ lies in $S\setminus(d+S)$, the degree of a non-zero multiple of $u$ lies in
$d+S$, so $V_d\cap uA=0$. The set $S\setminus(d+S)$ contains exactly one element in each class modulo $d$ (the least
element of $S$ in that class; here $d\in S$ is used), so $\dim V_d=d$. On the other hand
$\dim_kA/uA=\sum_P\ord_P(u)\deg P=-\ord_\infty(u)=d$, the sum being over the closed points of $C$, because $\infty$
is rational.
\end{proof}
The space $V_d$, hence the notion of Wilson prime, depends on the model. For $a=2$ this is the definition of
\cite{G1,G2,G3}; in $\F_q[t]$ the analogous product is Thakur's $F_d$ \cite{T13,T24}, and the generalisation to
other function fields is asked for in \cite[Section 7, Question (2)]{T24}.

\subsection*{The operators $D$ and $E$}
Write $F_x,F_y,F_{xy}$ for the partial derivatives of $F$ and $F_{xx}^{(2)},F_{yy}^{(2)}$ for its second Hasse
partial derivatives (the coefficients of $s^2$ in $F(x+s,y)$ and $F(x,y+s)$), all read in $A$. As $C$ is smooth,
$\Omega_{A/k}$ is free on the differential $\omega$ with $dx=F_y\,\omega$, $dy=-F_x\,\omega$, which has neither zero
nor pole on $C$, and there is a unique $k$-derivation $D$ of $A$ with $du=D(u)\,\omega$:
\[ Dx=F_y,\qquad Dy=-F_x. \]
For a prime element $\pi$ the zeros of $\pi$ are simple, so $D\pi$ is a unit modulo $\pi$. Let $K$ be the fraction
field of $A$. As $F_y\ne0$, $x$ is a separating element of $K$; let $\dd=\dd^{(1)}$, $\dhh$ be the first two Hasse
derivatives of $K$ with respect to $x$, i.e.\ the coefficients of the $k$-algebra homomorphism $K\to K[[t]]$,
$u\mapsto\sum_n\dd^{(n)}u\,t^n$, which extends $x\mapsto x+t$ \cite{HS}. Then $D=F_y\,\dd$. Define
\begin{equation}\label{E}
E(u)=F_y^2\,\dhh u+\bigl(F_yF_{xy}-F^{(2)}_{yy}F_x\bigr)\,\dd u .
\end{equation}
By Lemma~\ref{lem:taylor}, $E$ maps $A$ into $A$, and it is the unique $k$-linear map $A\to A$ such that
\begin{equation}\label{Erule}
E(uv)=uE(v)+vE(u)+D(u)D(v),\qquad E(x)=F_yF_{xy}-F^{(2)}_{yy}F_x,\qquad E(y)=-F_yF^{(2)}_{xx}.
\end{equation}
If $p$ is odd, $E=\tfrac12\bigl(D^2+F_{xy}D\bigr)$. For $F=y^2+h(x)y-f(x)$ these are the operators of \cite{G3}.

\subsection*{The element $K_\pi$}
In $A\otimes_kA$ write $u_1=u\otimes1$, $u_2=1\otimes u$, and let $\mu\colon A\otimes A\to A$ be the multiplication.
Let $G\in A\otimes A$ be the image of the polynomial $\bigl(F(x_1,y_1)-F(x_1,y_2)\bigr)/(y_1-y_2)$. By
Lemma~\ref{lem:R0} there is, for a prime element $\pi$, a unique $R_0\in A\otimes A$ with
\begin{equation}\label{R0}(x_1-x_2)R_0=(\pi_1-\pi_2)\,G .\end{equation}
By Lemma~\ref{lem:res}, $A\otimes A=(V_d\otimes A)\oplus(\pi A\otimes A)$, so there are unique $R\in V_d\otimes A$ and
$\varkappa\in A\otimes A$ with
\begin{equation}\label{dec} R_0=R+\pi_1\varkappa, \end{equation}
and we put $K_\pi=-\mu(\varkappa)\in A$.
\begin{theorem}\label{thm:main}
Let $\pi$ be a prime element of $A$ of degree $d\ge2$. Then
\[ W_d\equiv-1+\pi\,\frac{E(\pi)+K_\pi D\pi}{(D\pi)^2}\pmod{\pi^2}. \]
In particular $\pi$ is a Wilson prime if and only if $\pi$ divides $E(\pi)+K_\pi\,D\pi$.
\end{theorem}
\begin{proposition}\label{prop:supp}
$\varkappa=\sum_{s\in S,\ s<2g}m_s\otimes c_s$ with $c_s\in A$; so $K_\pi=-\sum_{s\in S,\,s<2g}m_s\,c_s$ involves at
most $g$ terms. If $R_0\in V_d\otimes A$, then $K_\pi=0$.
\end{proposition}

\subsection*{The curves $y^a=f(x)$}
Let now $F=y^a-f(x)$ with $\deg f=b$, and write $f^{[2]}$, $P^{[2]}$ for second Hasse derivatives of polynomials in
one variable.
\begin{proposition}\label{prop:K}
Let $P\in k[T]$ be of degree $n\ge1$ and $\pi=P(y)$. Then the element $R_0$ defined by \eqref{R0} lies in
$V_d\otimes A$, where $d=bn$. If $\pi$ is a prime element, then $K_\pi=0$ and
\[ W_d\equiv-1+\pi\,\frac{f'(x)^2\,P^{[2]}(y)+a\,y^{a-1}f^{[2]}(x)\,P'(y)}{P'(y)^2f'(x)^2}\pmod{\pi^2}. \]
\end{proposition}
\begin{theorem}\label{thm:crit}
Assume that $f'$ is a non-zero constant and that $f^{[2]}=0$ (the second condition follows from the first if $p$ is
odd; for $p=2$ the two conditions mean $f\in cx+k[x^4]$, $c\ne0$). Let $P\in k[T]$ be such that $P(y)$ is a prime
element of $A$. Then $P(y)$ is a Wilson prime if and only if $P^{[2]}=0$, i.e.\ if and only if all the exponents of
$P$ are congruent to $0$ or $1$ modulo $p$ when $p$ is odd, modulo $4$ when $p=2$.
\end{theorem}
The curve is automatically smooth under these hypotheses, and $p$ divides $b$, so $p\nmid a$. The criterion is the
one of Thakur for the primes of $\F_q[t]$ \cite[Theorem 2.9]{T13}, with $y$ in the role of $t$. For $a=2$ and $p$
odd, Proposition~\ref{prop:K} and Theorem~\ref{thm:crit} are in \cite{G4}.
\begin{theorem}\label{thm:infodd}
Let $p$ be an odd prime, $a\ge2$ an integer prime to $p$, $\alpha\in\F_p^\times$ and
$A=\F_p[x,y]/(y^a-x^p+x-\alpha)$, of genus $(a-1)(p-1)/2$.
\begin{enumerate}
\item If $p\ge5$, let $r$ be a prime divisor of $p-1$, chosen odd if $p\equiv3\pmod4$, let $o$ be the order of $r$
modulo $p$ and $c$ a primitive root modulo $p$. For every $j\ge1$ such that $t=r^{oj}>a$, the element $y^t-c$ is a
Wilson prime of $A$, of degree $pt$.
\item If $p=3$, then for every $j\ge0$ such that $3\cdot25^j>a$, the element $y^{4\cdot25^j}+y^{25^j}-1$ is a
Wilson prime of $A$, of degree $12\cdot25^j$.
\end{enumerate}
In particular $A$ has infinitely many Wilson primes.
\end{theorem}
\begin{theorem}\label{thm:inftwo}
Let $a\ge3$ be odd and $A=\F_2[x,y]/(y^a-x^4-x-1)$, of genus $3(a-1)/2$. For every $j\ge0$ such that $8\cdot73^j>a$,
the element $y^{9\cdot73^j}+y^{73^j}+1$ is a Wilson prime of $A$, of degree $36\cdot73^j$. In particular $A$ has
infinitely many Wilson primes.
\end{theorem}
For $a=2$, Theorem~\ref{thm:infodd} is \cite{G4}. Theorem~\ref{thm:inftwo} gives the first infinite families in
characteristic $2$ outside $\F_q[t]$ that we know of; for $\F_q[t]$ see \cite{SSTT} and
\cite[Theorem 2.10]{T13}.

\section{Proof of Lemma \ref{lem:cab}}
Let $F_1$ be an irreducible factor of $F$ over $\bar k$ and $L$ the function field of $F_1=0$.
As $F$ is monic in $y$, $F_1$ is not in $\bar k[x]$, so $x$ is not constant in $L$; let $v$ be a pole of $x$,
$v(x)=-m<0$. If $v(y)\ge0$, the term $\alpha x^b$ of $F$ would have valuation $-bm$, strictly smaller than all the
others (the term $y^a$ has valuation $\ge0$ and the others have $i<b$), which is impossible; so $v(y)=-n<0$. The terms of $F$ have valuations $-an$, $-bm$ and
$-(im+jn)$ with $ai+bj<ab$. If $an\ge bm$, then $im+jn=\tfrac{m}{a}(ai+bj)+j\bigl(n-\tfrac{bm}{a}\bigr)<bm+(an-bm)=an$
(use $ai+bj<ab$ and $0\le j<a$); so if $an>bm$ the term $y^a$ alone has least valuation, impossible. Symmetrically, if $an<bm$ then $im+jn=\tfrac nb(ai+bj)+i\bigl(m-\tfrac{an}{b}\bigr)<bm$ and the term
$\alpha x^b$ alone has least valuation, impossible. Hence $an=bm$, and as $\gcd(a,b)=1$, $m=ae$, $n=be$ with $e\ge1$. The ramification index of $v$ over
the pole of $x$ in $\bar k(x)$ is $m\ge a$, while $[L:\bar k(x)]=\deg_yF_1\le a$. So $F_1=F$, $v$ is the only pole of
$x$, $e=1$, $v(x)=-a$, $v(y)=-b$. Being unique, this place is defined over $k$. As $C$ is smooth, $A$ is integrally
closed, hence it is the integral closure of $k[x]$ in its fraction field, i.e.\ the ring of functions regular
outside $\infty$; so $A^\times=k^\times$. The basis is clear ($F$ is monic in $y$), the degrees $ai+bj$ with
$0\le j<a$ are distinct since $\gcd(a,b)=1$, and the number of gaps of $S$ is the genus by the Weierstrass gap
theorem; it equals $(a-1)(b-1)/2$.

Finally suppose $F_y=0$ in $A$. Its degree in $y$ is less than $a$, so $F_y=0$ as a polynomial, $F\in k[x,y^p]$ and
$p\mid a$, hence $p\nmid b$ and $F_x=-b\alpha x^{b-1}+\cdots$, which is written in the monomial basis, is an
element of $A$ of degree $a(b-1)>0$ (recall $b\ge2$).
It has a zero on $C$, which is then a singular point. So $F_y\ne0$ in $A$. \qed

\section{Reduction to a linear coefficient}
Fix a prime element $\pi$ of degree $d$, $\mathbf F_\pi=A/\pi$, $\rho_\pi\colon V_d\to\mathbf F_\pi$ the bijection of
Lemma~\ref{lem:res}, and define the $k$-linear map $\delta_\pi\colon\mathbf F_\pi\to\mathbf F_\pi$ by
$\delta_\pi(\rho_\pi(v))=D(v)\bmod\pi$. Every $k$-linear endomorphism of $\mathbf F_\pi$ is uniquely
$z\mapsto\sum_{j=0}^{d-1}\lambda_jz^{q^j}$; let $\lambda_0$ be the coefficient of $z$ for $\delta_\pi$.
\begin{proposition}\label{prop:lin}
$W_d\equiv-1+\pi\lambda_0/D\pi\pmod{\pi^2}$.
\end{proposition}
\begin{lemma}\label{lem:trace}
$\tr_k(M_u\circ\delta_\pi)=\Tr_{\mathbf F_\pi/k}(u\lambda_0)$ for $u\in\mathbf F_\pi$, where $M_u$ is multiplication
by $u$.
\end{lemma}
The proofs are those of \cite[Proposition 8 and Lemma 9]{G3}: they use only that $A$ is a Dedekind domain whose
module of differentials is free on $\omega$, and Lemma~\ref{lem:res}. We recall them. \emph{Lemma~\ref{lem:trace}.}
Let $\phi$ be the $q$-Frobenius of $\mathbf F_\pi$. For $0<j<d$ the trace $\tr_k(M_b\phi^j)$ is $k$-linear in $b$,
hence equal to $\Tr(c_jb)$ for some $c_j$; conjugation by $M_\zeta$ gives $\Tr(c_jb)=\Tr(c_jb\zeta^{q^j-1})$ for all
$b$, so $c_j(1-\zeta^{q^j-1})=0$, and $c_j=0$ on taking $\zeta$ a generator of $\mathbf F_\pi^\times$; finally
$\tr_k(M_b)=\Tr_{\mathbf F_\pi/k}(b)$. \emph{Proposition~\ref{prop:lin}.} The completion of $A$
at $\pi$ is $\mathbf F_\pi[[\pi]]$; writing $u\equiv\bar u+\delta(u)\pi\pmod{\pi^2}$, $\delta$ is a $k$-derivation
with $\delta(\pi)=1$, so $\delta=\overline{D(\cdot)}/\overline{D\pi}$. The polynomial $e(z)=\prod_{v\in V_d}(z-v)$ is
$k$-linear with coefficient of $z$ equal to $W_d$, and $e(z)\equiv z^{q^d}-z+\pi g(z)\pmod{\pi^2}$ with $g$
$k$-linear of degree less than $q^d$. For $v\in V_d$, $v^{q^d}\equiv\bar v\pmod{\pi^2}$, so
$0=e(v)\equiv\bar v-v+\pi g(\bar v)$, i.e.\ $g(\bar v)=\delta(v)$; hence $g=\delta_\pi/\overline{D\pi}$, and one
compares the coefficients of $z$.

\section{The pairing and the kernel}
For $u,v\in A$ put $\langle u,v\rangle=-\Res_\infty(uv\,\omega/\pi)$.
\begin{lemma}\label{lem:pair}
$\langle u,v\rangle=\Tr_{\mathbf F_\pi/k}\bigl(\bar u\bar v/\overline{D\pi}\bigr)$. It induces a non-degenerate
symmetric $k$-bilinear form on $\mathbf F_\pi$ with $\langle uv,z\rangle=\langle u,vz\rangle$.
\end{lemma}
\begin{proof}
$uv\,\omega/\pi$ has poles only at $\infty$ and at the zeros of $\pi$, which are simple and form one Galois orbit. As
$d\pi=D\pi\,\omega$, the residue at a zero $Q$ is $(uv/D\pi)(Q)$. Apply the residue theorem.
\end{proof}
\begin{lemma}\label{lem:R0}
For every $u\in A$ there is a unique $R_0(u)\in A\otimes A$ with $(x_1-x_2)R_0(u)=(u_1-u_2)G$.
\end{lemma}
\begin{proof}
$A\otimes A$ is a domain because $C$ is geometrically integral; uniqueness follows. We have
$A\otimes A/(x_1-x_2)\cong A[Y]/(F(x,Y))$, with $Y$ the image of $y_2$. Writing $u=\sum_jc_j(x)y^j$, the image of
$u_1-u_2$ is $\sum_jc_j(x)(y^j-Y^j)=(y-Y)\,c(Y)$ with $c\in A[Y]$, and the image of $(y_1-y_2)G$ is
$F(x,y)-F(x,Y)=-F(x,Y)$. So the image of $(u_1-u_2)G$ is $-c(Y)F(x,Y)=0$.
\end{proof}
\begin{lemma}\label{lem:repro}
Write $R_0=R_0(\pi)=\sum_ir_i\otimes s_i$. Then $\sum_i\langle u,s_i\rangle\,r_i\equiv u\pmod\pi$ for every $u\in A$.
\end{lemma}
\begin{proof}
As $\pi$ generates a radical ideal, it suffices to evaluate at a zero $P=(x_P,y_P)\in C(\bar k)$ of $\pi$, the
pairing being extended $\bar k$-linearly in the second variable. By \eqref{R0} and $\pi(P)=0$,
$R_0(P,\cdot)=-\pi\cdot C_P$ with $C_P=\gamma(y)/(x_P-x)$, where $\gamma(Y)=F(x_P,Y)/(Y-y_P)\in\bar k[Y]$. So the left
side is $\Res_\infty(u\,C_P\,\omega)$, and we must show that $u\,C_P\,\omega$ has, on $C$, a single pole, simple, at
$P$, with residue $-u(P)$.

Let $Q=(x_P,y_Q)$ be a point of $C$ on the line $x=x_P$ and $e_Q$ the multiplicity of $y_Q$ as a root of $F(x_P,Y)$,
so $F(x_P,Y)=(Y-y_Q)^{e_Q}U_Q(Y)$ with $U_Q(y_Q)\ne0$. If $F_y(Q)\ne0$, then $e_Q=1$ and $x-x_P$ is a uniformiser at
$Q$. If $F_y(Q)=0$, then $F_x(Q)\ne0$, $s=y-y_Q$ is a uniformiser at $Q$, and expanding $F(x_P+\xi,y_Q+s)=0$ gives
$\xi=x-x_P=-U_Q(y_Q)\,s^{e_Q}/F_x(Q)+O(s^{e_Q+1})$. In both cases $\ord_Q(x-x_P)=e_Q\le\ord_Q\bigl((y-y_Q)^{e_Q}\bigr)$.

For $Q\ne P$, $\gamma(Y)$ is divisible by $(Y-y_Q)^{e_Q}$, so $C_P$ is regular at $Q$. At $P$: if $F_y(P)\ne0$,
then $\gamma(y_P)=F_y(P)$ and $u\,C_P\,dx/F_y$ has a simple pole with residue $-u(P)$. If $F_y(P)=0$, then
$\gamma(y)=s^{e_P-1}U_P(y)$ and, with $\omega=-dy/F_x$ and the expansion of $\xi$,
$C_P=F_x(P)\,s^{-1}(1+O(s))$ and $u\,C_P\,\omega=-u(P)\,s^{-1}ds\,(1+O(s))$. The residue theorem gives
$\Res_\infty(u\,C_P\,\omega)=u(P)$.
\end{proof}
\begin{lemma}\label{lem:taylor}
Let $\tau\colon A\otimes A\to K[[t]]$ be the ring homomorphism $\tau(u\otimes v)=v\sum_n\dd^{(n)}u\,t^n$, and let
$D_1=D\otimes1$. For $\Phi\in A\otimes A$ write $\tau(\Phi)=\Phi_0+\Phi_1t+\cdots$. Then $\mu(\Phi)=\Phi_0$ and
$\mu(D_1\Phi)=F_y\,\Phi_1$. Consequently, for every $u\in A$,
\[ \mu(R_0(u))=D(u),\qquad \mu\bigl(D_1R_0(u)\bigr)=E(u), \]
so $E(A)\subset A$, and \eqref{Erule} holds.
\end{lemma}
\begin{proof}
$\mu(\Phi)=\Phi_0$ is clear. The maps $\tau\circ D_1$ and $\tau\bigl((F_y)_1\bigr)\frac{d}{dt}\circ\tau$ are
derivations of $A\otimes A$ into $K[[t]]$ over $\tau$; both vanish on $1\otimes A$ and both send $x_1$ to
$\tau((F_y)_1)$. The relation $\tau((F_y)_1)\,\vartheta(y_1)=-\tau((F_x)_1)\,\vartheta(x_1)$, valid for both derivations
$\vartheta$ because $F(x_1,y_1)=0$, and the fact that $\tau((F_y)_1)$ has constant term $F_y\ne0$, show that they
agree on $y_1$; so they are equal, and taking constant terms gives $\mu(D_1\Phi)=F_y\Phi_1$.

Now $\tau(x_1-x_2)=t$ and $\tau(u_1-u_2)=\dd u\,t+\dhh u\,t^2+\cdots$. In $k[x_1,y_1,y_2]$ we have
$G=\sum_{n\ge1}F^{(n)}_y(x_1,y_2)(y_1-y_2)^{n-1}$, with $F^{(n)}_y$ the Hasse derivatives in $y$; as
$\tau(y_1-y_2)=\dd y\,t+\cdots$, we get $\tau(G)=F_y+\bigl(F_{xy}+F^{(2)}_{yy}\,\dd y\bigr)t+\cdots$. Hence
$\tau(R_0(u))=F_y\,\dd u+\bigl(F_y\,\dhh u+(F_{xy}+F^{(2)}_{yy}\dd y)\,\dd u\bigr)t+\cdots$, which gives
$\mu(R_0(u))=D(u)$ and, since $F_y\,\dd y=Dy=-F_x$, $\mu(D_1R_0(u))=E(u)$ with $E$ as in \eqref{E}.

The product rule in \eqref{Erule} follows from \eqref{E} and $\dhh(uv)=u\dhh v+\dd u\,\dd v+v\dhh u$; $E(x)$ is read
on \eqref{E}. For $E(y)$: $(y_1-y_2)G=F(x_1,y_1)-F(x_1,y_2)=-\bigl(F(x_1,y_2)-F(x_2,y_2)\bigr)$, so
$R_0(y)=-\sum_{n\ge1}F^{(n)}_x(x_2,y_2)(x_1-x_2)^{n-1}$, $\tau(R_0(y))=-F_x-F^{(2)}_{xx}t-\cdots$ and
$E(y)=-F_yF^{(2)}_{xx}$. A $k$-linear map satisfying \eqref{Erule} is determined by its values on $x$ and $y$.
For $p$ odd, $D^2=F_y\dd(F_y\dd)=2F_y^2\dhh+F_y(F_{xy}+2F^{(2)}_{yy}\dd y)\dd$, whence $E=\frac12(D^2+F_{xy}D)$.
\end{proof}

\section{Proof of Theorem \ref{thm:main} and of Proposition \ref{prop:supp}}
Let $R$, $\varkappa$ be as in \eqref{dec}, and write $R=\sum_jm_j\otimes t_j$, the sum over the monomials of $V_d$.
As $R-R_0\in\pi A\otimes A$, Lemma~\ref{lem:repro} gives $\sum_j\langle m_i,t_j\rangle m_j\equiv m_i\pmod\pi$, hence
$\langle m_i,t_j\rangle=\delta_{ij}$ by Lemma~\ref{lem:res}. So $\tr_k(T)=\sum_j\langle T\bar m_j,\bar t_j\rangle$ for
every endomorphism $T$ of $\mathbf F_\pi$, and with Lemma~\ref{lem:pair}
\[ \tr_k(M_u\circ\delta_\pi)=\sum_j\langle u\,D(m_j),t_j\rangle=\langle u,\Theta\rangle,\qquad
\Theta:=\sum_jD(m_j)\,t_j=\mu(D_1R). \]
By \eqref{dec} and Lemma~\ref{lem:taylor},
\[ \Theta=\mu(D_1R_0)-\mu\bigl(D_1(\pi_1\varkappa)\bigr)=E(\pi)-D\pi\cdot\mu(\varkappa)-\pi\,\mu(D_1\varkappa)
\equiv E(\pi)+K_\pi D\pi\pmod\pi . \]
By Lemmas \ref{lem:trace} and \ref{lem:pair}, $\Tr(u\lambda_0)=\langle u,\Theta\rangle=\Tr(u\,\Theta/D\pi)$ for all
$u\in\mathbf F_\pi$, so $\lambda_0=\Theta/D\pi$ in $\mathbf F_\pi$, and Proposition~\ref{prop:lin} gives the theorem.

For Proposition~\ref{prop:supp}, grade $A\otimes A$ by the degree in the first variable. The monomials occurring in
$G$ in the first variable are $y^l$, $l\le a-1$, and $x^iy^l$ with $ai+b(l+1)<ab$; so $G$ has first degree
$b(a-1)$, and $(\pi_1-\pi_2)G$ has first degree at most $d+ab-b$. Multiplication by $x_1-x_2$ raises the first
degree by exactly $a$, so $R_0$ has first degree at most $d+ab-a-b=d+2g-1$. The decomposition \eqref{dec} is
obtained by removing, in decreasing order, the components $m_{d+s}\otimes r$ with $s\in S$ by subtracting a multiple
of $\pi_1(m_s\otimes r)$, which has first degree $d+s$; so only $s\le2g-1$ occur. If $R_0\in V_d\otimes A$ then
$\varkappa=0$ by uniqueness. \qed

\section{The curves $y^a=f(x)$}
\begin{proof}[Proof of Proposition \ref{prop:K}]
Here $G=(y_1^a-y_2^a)/(y_1-y_2)$. Write $P(T_1)-P(T_2)=(T_1-T_2)Q(T_1,T_2)$ and
$f(X_1)-f(X_2)=(X_1-X_2)\Phi(X_1,X_2)$. Then
$(\pi_1-\pi_2)G=Q(y_1,y_2)(y_1^a-y_2^a)=Q(y_1,y_2)(x_1-x_2)\Phi(x_1,x_2)$, so $R_0=Q(y_1,y_2)\Phi(x_1,x_2)$. In the
first variable $R_0$ is a combination, with coefficients in $A$, of the elements $y^lx^i$ with $0\le l\le n-1$,
$0\le i\le b-1$. Write $l=J+ae$ with $0\le J<a$; then $y^lx^i=y^Jf^ex^i$ is a combination of monomials $x^Iy^J$
with $I\le be+b-1$. Let $J'\in[0,a)$ be congruent to $J-n$ modulo $a$ and $m=(n-J+J')/a$. Then
$\deg(x^Iy^J)-d=aI+bJ-bn=a(I-bm)+bJ'$, which belongs to $S$ if and only if $I\ge bm$. But $n\ge l+1=J+ae+1$ gives
$m>e$, so $bm\ge be+b>I$. Hence all these monomials are in $V_d$ and $R_0\in V_d\otimes A$; by
Proposition~\ref{prop:supp}, $K_\pi=0$ when $\pi$ is prime. By \eqref{Erule} and induction,
$E(y^n)=ny^{n-1}E(y)+\binom n2y^{n-2}D(y)^2$, so $E(P(y))=P'(y)E(y)+P^{[2]}(y)D(y)^2$, with $D(y)=f'(x)$,
$E(y)=a\,y^{a-1}f^{[2]}(x)$ and $D(P(y))=P'(y)f'(x)$. Insert in Theorem~\ref{thm:main}.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:crit}]
With $f'=c\in k^\times$ and $f^{[2]}=0$, Proposition~\ref{prop:K} shows that $\pi=P(y)$ is a Wilson prime if and
only if $\pi$ divides $P^{[2]}(y)$. As $\deg P^{[2]}(y)\le b(n-2)<bn$, this means $P^{[2]}(y)=0$ in $A$, i.e.\
$P^{[2]}=0$. The description by exponents follows from Lucas' theorem.
\end{proof}
\begin{lemma}\label{lem:prime}
Let $P\in k[T]$ be irreducible with a root $\theta$, and $F=y^a-f(x)$.
\begin{enumerate}
\item If $f=x^p-x+\alpha$, then $P(y)$ is a prime element of $A$ if and only if
$\Tr_{k(\theta)/\F_p}(\theta^a-\alpha)\ne0$.
\item If $p=2$ and $f=x^4+x+\alpha$, then $P(y)$ is a prime element of $A$ if and only if $[k(\theta):\F_2]$ is odd
and $\Tr_{k(\theta)/\F_2}(\theta^a+\alpha)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
$A/P(y)\cong L[x]/(f(x)-\theta^a)$ with $L=k(\theta)$. (1) $x^p-x-\beta$ is irreducible over a finite field $L$ of
characteristic $p$ if and only if $\Tr_{L/\F_p}(\beta)\ne0$ \cite[Corollary 3.79]{LN}. (2) Let $\beta=\theta^a+\alpha$
and $\rho$ a root of $x^4+x+\beta$; its roots are $\rho+c$, $c\in\F_4$. If $[L:\F_2]$ is even, $\F_4\subset L$ and
the Frobenius of $L$ maps $\rho$ to $\rho+c$ with $2c=0$, so $\rho$ has degree at most $2$ over $L$. If it is odd,
put $u=\rho^2+\rho$, so $u^2+u=\beta$: $[L(u):L]=2$ if and only if $\Tr_{L/\F_2}(\beta)=1$, and then $x^2+x-u$ is
irreducible over $L(u)$ because $\Tr_{L(u)/\F_2}(u)=\Tr_{L/\F_2}(1)=1$, the conjugates of $u$ over $L$ having sum
$1$.
\end{proof}
\begin{lemma}\label{lem:newton}
Let $g\in k[T]$ be monic of degree $n_0$ with $g(0)\ne0$, $n_1<n_0$ the degree of $g-T^{n_0}$, $N\ge1$,
and $\theta_1,\dots,\theta_n$ the roots of $g(T^N)$ counted with multiplicity, $n=n_0N$. Then $\sum_i\theta_i^a=0$ for
$1\le a<(n_0-n_1)N$.
\end{lemma}
\begin{proof}
The elementary symmetric functions $e_1,\dots,e_a$ of the roots vanish, and Newton's identities express
$\sum_i\theta_i^a$ as an integral combination of products involving $e_1,\dots,e_a$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:infodd}]
(1) Let $P=T^t-c$. As $r^o\equiv1\pmod p$, $t\equiv1\pmod p$. By \cite[Theorem 3.75]{LN}, $T^t-c$ is irreducible
over $\F_p$ if every prime factor of $t$ divides the order $e$ of $c$ in $\F_p^\times$ but not $(p-1)/e$, and
$p\equiv1\pmod4$ if $4\mid t$; here $e=p-1$, the only prime factor of $t$ is $r$, and $4\mid t$ only if $r=2$, in
which case $p\equiv1\pmod4$. By Lemma~\ref{lem:newton} ($n_0=1$, $n_1=0$, $N=t>a$),
$\Tr_{\F_p(\theta)/\F_p}(\theta^a)=0$, so $\Tr(\theta^a-\alpha)=-t\alpha=-\alpha\ne0$ and $P(y)$ is a prime element
by Lemma~\ref{lem:prime}. Finally $P^{[2]}=\binom t2T^{t-2}=0$ since $p\mid t-1$; apply Theorem~\ref{thm:crit}.

(2) Let $g=T^4+T-1$ and $P_j=g(T^{25^j})$. The polynomial $g$ is irreducible over $\F_3$ and its roots have order
$80$ (machine verification); as $5$ divides $80$ but not $(3^4-1)/80$, and $25^j$ is odd, $P_j$ is irreducible by
\cite[Theorem 3.35]{LN} for $j\ge1$. Its degree $n=4\cdot25^j$ is $1$ modulo $3$, and by Lemma~\ref{lem:newton} ($n_0=4$,
$n_1=1$) the trace of $\theta^a$ vanishes for $a<3\cdot25^j$; so $\Tr(\theta^a-\alpha)=-n\alpha=-\alpha\ne0$ and
$P_j(y)$ is a prime element. Its exponents are $0$ or $1$ modulo $3$; apply Theorem~\ref{thm:crit}.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:inftwo}]
Here $f=x^4+x+1$ satisfies $f'=1$, $f^{[2]}=0$, and $\gcd(a,4)=1$. Let $g=T^9+T+1$ and $P_j=g(T^{73^j})$. The
polynomial $g$ is irreducible over $\F_2$ and its roots have order $73$ (machine verification); $73$ does not
divide $(2^9-1)/73=7$, and $73^j$ is odd, so $P_j$ is irreducible by \cite[Theorem 3.35]{LN} for $j\ge1$. Its degree $n=9\cdot73^j$ is odd, and by
Lemma~\ref{lem:newton} ($n_0=9$, $n_1=1$) the trace of $\theta^a$ vanishes for $a<8\cdot73^j$, so
$\Tr_{\F_2(\theta)/\F_2}(\theta^a+1)=n=1$ and $P_j(y)$ is a prime element by Lemma~\ref{lem:prime}(2), of degree
$4n$. As $73\equiv1\pmod4$, the exponents $9\cdot73^j$, $73^j$, $0$ are $0$ or $1$ modulo $4$; apply
Theorem~\ref{thm:crit}.
\end{proof}

\section{Numerical verification}\label{sec:num}
The ancillary script \texttt{verify\_wilson\_plane\_curves.py} (pure Python, no argument, about one minute and a
half) works over prime fields. For a prime element $\pi$ of degree $d$ it computes $W_d$ modulo $\pi^2$ from
Definition~\ref{def} (as a plain product when $p^d\le4000$, otherwise through the $k$-linear polynomial
$\prod_{v\in V_d}(z-v)$ built one basis vector at a time), builds $R_0$, $R$, $\varkappa$, and checks
$W_d\equiv-1\pmod\pi$, $\mu(R_0)=D\pi$, $\mu(D_1R_0)=E(\pi)$ with $E$ computed from \eqref{Erule}, the support of
$\varkappa$ (Proposition~\ref{prop:supp}) and the congruence of Theorem~\ref{thm:main}. Smoothness of each curve is
checked by verifying that $F_x$ and $F_y$ generate the unit ideal of $A$.
\begin{itemize}
\item \emph{Theorem~\ref{thm:main}}: all prime elements, up to units, of degree at most the bound indicated, on the
$17$ curves of the table: $1124$ prime elements, of which $39$ are Wilson primes, no failure. The first curve is
one of those of \cite{G3}, and the counts agree with the table given there.
\item \emph{Proposition~\ref{prop:K}, Theorem~\ref{thm:crit}, Lemma~\ref{lem:prime}}: on ten curves $y^a=f(x)$
($p=2,3,5,7$; $a=2,3,4,5$), all irreducible $P$ of small degree: the primality criteria of Lemma~\ref{lem:prime}
on the seven curves where they apply, and, for the $109$ prime elements $P(y)$ found, $K_\pi=0$, the formula for
$E(P(y))$, and Theorem~\ref{thm:crit} on the seven curves satisfying its hypotheses.
\item \emph{Families}: the Wilson property is checked from the definition for $y^9+y+1$ on $y^3=x^4+x+1$ and on
$y^5=x^4+x+1$ over $\F_2$ (degree $36$; these are the cases $j=0$, $a=3,5$ of Theorem~\ref{thm:inftwo}), for
$y^4+y-1$ on $y^2=x^3-x+1$ over $\F_3$ (degree $12$; the case $j=0$, $a=2$ of Theorem~\ref{thm:infodd}(2)), and for
two instances of Theorem~\ref{thm:crit} not covered by Theorem~\ref{thm:infodd}: $y^4+y-1$ on $y^5=x^3-x+1$ over
$\F_3$ (degree $12$) and $y^6+3y^5+y+1$ on $y^3=x^5-x+1$ over $\F_5$ (degree $30$). No member of the family of
Theorem~\ref{thm:infodd}(1) is checked by the script. The two
machine facts used in the proofs of Theorems \ref{thm:infodd}(2) and \ref{thm:inftwo} are checked as well.
\end{itemize}
\begin{center}\small
\begin{tabular}{clcccl}
$p$&curve&$g$&$d\le$&primes&Wilson (degrees)\\\hline
$3$&$y^2=x^3+2x+2$&$1$&$6$&$212$&$15$ ($3,5,6$)\\
$2$&$y^2+y=x^3+x+1$&$1$&$9$&$120$&$5$ ($2,5$)\\
$2$&$y^2+xy=x^5+x^2+1$&$2$&$9$&$65$&$0$\\
$2$&$y^3=x^4+x+1$&$3$&$13$&$61$&$1$ ($4$)\\
$2$&$y^3+xy+y=x^4+x^2+1$&$3$&$11$&$48$&$0$\\
$2$&$y^3+y^2+xy=x^4+1$&$3$&$12$&$203$&$2$ ($4,12$)\\
$3$&$y^3+y=x^4$&$3$&$9$&$53$&$0$\\
$3$&$y^3+y^2=x^4+2x+2$&$3$&$8$&$74$&$5$ ($4,6,7$)\\
$5$&$y^3+xy=x^4+x+2$&$3$&$6$&$24$&$0$\\
$7$&$y^3=x^4+x+1$&$3$&$4$&$7$&$1$ ($4$)\\
$5$&$y^3=x^2+1$&$1$&$4$&$29$&$0$\\
$3$&$y^4=x^3-x+1$&$3$&$9$&$54$&$3$ ($3,9$)\\
$3$&$y^4+xy=x^3+x^2+2$&$3$&$8$&$72$&$5$ ($4,7$)\\
$2$&$y^3+xy+y=x^5+1$&$4$&$11$&$35$&$0$\\
$2$&$y^5=x^4+x+1$&$6$&$14$&$11$&$1$ ($4$)\\
$2$&$y^4+y=x^3+1$&$3$&$12$&$31$&$1$ ($4$)\\
$2$&$y^5+y^2+xy=x^3+x+1$&$4$&$11$&$25$&$0$\\
\end{tabular}
\end{center}
These computations cover prime fields and the listed cases only. The members of the infinite families other than
those listed above are not verified numerically; their Wilson property rests on the proofs.

\section{Status}
Lemma~\ref{lem:cab}, Theorem~\ref{thm:main}, Propositions \ref{prop:supp}, \ref{prop:K} and Theorems
\ref{thm:crit}, \ref{thm:infodd}, \ref{thm:inftwo} are proved above; two facts (irreducibility and order of
$T^4+T-1$ over $\F_3$ and of $T^9+T+1$ over $\F_2$) are machine verifications. Nothing in this note has been
checked by a third party, and \cite{G1,G2,G3,G4} have not been either. We found no earlier work on Wilson primes
outside $\F_q[t]$ in the literature we consulted; we do not claim that this search is exhaustive. Open: the prime
ideals that are not principal; an explicit expression of $K_\pi$ in terms of the leading coefficients of $\pi$
beyond the hyperelliptic case \cite{G3}; infinitely many Wilson primes on the four rings of class number one in
characteristic $2$ and $3$ other than the families of \cite{G1}.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}